\RequirePackage{fix-cm}
\documentclass[preprint,3p,12pt]{elsarticle}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amsthm,amssymb,amsfonts}
\usepackage{mathtools}
\usepackage{enumerate}
\usepackage{tikz}
\usetikzlibrary{arrows,calc,positioning,decorations.pathreplacing}
\usepackage[pdfusetitle=false]{hyperref}
\usepackage{xcolor}
\hypersetup{
    colorlinks=true,
    linkcolor=blue,
    filecolor=blue,
    urlcolor=blue,
    citecolor=cyan
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\bhn}{\widetilde{\alpha}}

\journal{Journal of Combinatorial Theory, Series B}

\begin{document}

\begin{frontmatter}

\title{Bipartite holes and \(k\)-leaf-connectedness}

\author[inst1]{Zhongxian Ma}
\ead{mzzxxxxxx@163.com}

\author[inst1]{Xiaoling Ma\corref{cor1}}
\ead{mxl2018@163.com}
\cortext[cor1]{Corresponding author.}

\address[inst1]{College of Mathematics and Systems Science, Xinjiang University, Urumqi Xinjiang 830017, China}

\begin{abstract}
An $(s,t)$-bipartite-hole in a graph $G$ consists of two disjoint vertex sets of sizes $s$ and $t$ with no edges between them. The bipartite-hole-number $\bhn(G)$, introduced by McDiarmid and Yolov, is the minimum integer $r$ such that $G$ contains no $(s,t)$-bipartite-hole for some positive integers $s, t$ with $s + t = r + 1$.
For an integer $k \ge 2$, a graph is $k$-leaf-connected if it has order at least $k + 1$ and every $k$-subset of its vertices is the exact leaf set of some spanning tree.

We prove a Fan-type theorem for $k$-leaf-connectedness: for every integer $k \ge 2$, every $(k+1)$-connected graph $G$ satisfying $\max\{d_G(x), d_G(y)\} \ge \bhn(G) + 1$ for all vertices $x, y$ with $d_G(x, y) = 2$ is $k$-leaf-connected. In fact, for every $k$-subset $S \subseteq V(G)$, the graph $G - S$ admits a spanning tree with the minimum possible number of leaves whose entire leaf set matches into $S$. Applying this stronger conclusion to $G \vee K_k$ shows that every connected graph $G$ of order at least $2$ satisfying $\max\{d_G(u), d_G(v)\} \ge \bhn(G) - k + 1$ for all distinct nonadjacent vertices $u, v$ has a spanning tree with at most $k$ leaves, whereas the corresponding distance-$2$ condition fails for every $k \ge 2$. These results strictly strengthen the corresponding Ore-type and Dirac-type bounds, extend a theorem of Broersma and Tuinstra (1998), and sharpen recent hamiltonian-connectedness and traceability bounds of Li and Liu (2026). All degree and connectivity bounds are best possible for every $k \ge 2$.
\end{abstract}


\end{frontmatter}

%% ============================================================================
\section{Introduction}
\label{sec:intro}

All graphs considered are finite and simple. Undefined terminology follows \cite{Bondy2008}. For a graph $G$ of order $n = |V(G)|$, let $\delta(G)$ and $\kappa(G)$ denote its minimum degree and vertex connectivity (with $\kappa(K_n) = n - 1$), and let $\sigma_2(G) = \min\{d_G(u) + d_G(v) : u \ne v,\ uv \notin E(G)\}$ (with $\sigma_2(K_n) = \infty$). For vertices $x, y \in V(G)$, $d_G(x, y)$ denotes the distance (length of a shortest path) between $x$ and $y$ in $G$. For a subgraph $H$ of $G$, $N_H(x)$ and $d_H(x) = |N_H(x)|$ denote the neighborhood and degree of $x$ in $H$ when $x \in V(H)$, and $N_G(x) \cap V(H)$ and $|N_G(x) \cap V(H)|$ when $x \in V(G) \setminus V(H)$. For $U, W \subseteq V(G)$, set $N_G(U) = (\bigcup_{u \in U} N_G(u)) \setminus U$. When $U \cap W = \emptyset$, $[U, W]$ denotes the set of edges between $U$ and $W$, and $U, W$ are \emph{anticomplete} if $[U, W] = \emptyset$. For vertex-disjoint graphs $G$ and $H$, $G \cup H$ and $G \vee H$ denote their disjoint union and join.

Fix an integer $k \ge 2$. Two natural generalizations of Hamilton paths constrain the leaves of a spanning tree in opposite ways. First, a spanning tree with at most $k$ leaves (a \emph{$k$-ended tree}) generalizes a Hamilton path ($k = 2$). Broersma and Tuinstra \cite{Broersma1998} proved that every connected graph $G$ of order $n \ge 2$ with $\sigma_2(G) \ge n - k + 1$ has such a tree. Second, a graph $G$ of order $n \ge k + 1$ is \emph{$k$-leaf-connected} if every $k$-subset $S \subseteq V(G)$ is the exact leaf set of some spanning tree $T$ of $G$ (we say that $T$, or $G$, \emph{realizes} $S$). In particular, $2$-leaf-connectedness coincides with \emph{hamiltonian-connectedness}. Note that $k$-leaf-connectedness requires $\kappa(G) \ge k + 1$ whenever $n \ge k + 2$, since deleting all leaves of a tree of order at least $3$ leaves a connected tree. Introducing this notion to extend Ore's theorem \cite{Ore1963}, Gurgel and Wakabayashi \cite{Gurgel1986} proved that $\sigma_2(G) \ge n + k - 1$ ensures $k$-leaf-connectedness for $n \ge k + 1$. Later, Egawa, Matsuda, Yamashita, and Yoshimoto \cite{Egawa2008} showed that under the necessary hypothesis $\kappa(G) \ge k + 1$, the $k$-independent bound $\sigma_2(G) \ge n + 1$ suffices for every $k \ge 2$.

To unify Dirac's theorem \cite{Dirac1952} and the Chv\'{a}tal--Erd\H{o}s theorem \cite{Chvatal1972}, McDiarmid and Yolov \cite{Mcdiarmid2017} introduced the \emph{bipartite-hole-number}.

\begin{definition}[McDiarmid and Yolov \cite{Mcdiarmid2017}]
\label{def:bhn}
For positive integers $s$ and $t$, an \emph{$(s,t)$-bipartite-hole} (or simply an \emph{$(s,t)$-hole}) in a graph $G$ consists of two disjoint subsets $A, B \subseteq V(G)$ with $|A| = s$, $|B| = t$, and $[A, B] = \emptyset$. The \emph{bipartite-hole-number} $\bhn(G)$ is the minimum positive integer $r$ such that there exist positive integers $s$ and $t$ with $s + t = r + 1$ for which $G$ contains no $(s,t)$-bipartite-hole.
\end{definition}

McDiarmid and Yolov \cite{Mcdiarmid2017} proved that every graph $G$ of order $n \ge 3$ with $\delta(G) \ge \bhn(G)$ is hamiltonian, a result since extended to various cycle and spanning-tree properties \cite{Chen2022,Draganic2024,Han2024}. For hamiltonian-connectedness, Zhou, Broersma, Wang, and Lu \cite{Zhou2024} showed that $\delta(G) \ge \bhn(G) + 1$ suffices when $n \ge 3$. Recently, Li and Liu \cite{LiLiu2026} established Ore-type counterparts, proving that $G$ is hamiltonian if $\kappa(G) \ge 2$ and $\sigma_2(G) \ge 2\bhn(G)$, traceable if $G$ is connected and $\sigma_2(G) \ge 2\bhn(G) - 2$, and hamiltonian-connected if $\kappa(G) \ge 3$ and $\sigma_2(G) \ge 2\bhn(G) + 1$.

Recall that Fan \cite{Fan1984} weakened Ore-type conditions to maximum-degree bounds on pairs of vertices at distance $2$. Our main theorem extends the hamiltonian-connectedness result of Li and Liu \cite{LiLiu2026} from $k = 2$ to all $k \ge 2$ while strengthening the hypothesis to a Fan-type condition on pairs at distance $2$ (equivalently, requiring the vertices of degree at most $\bhn(G)$ to induce a disjoint union of cliques at pairwise distance at least $3$).

\begin{theorem}
\label{thm:main-kleaf}
Let $k \ge 2$ be an integer, and let $G$ be a $(k+1)$-connected graph. If
\[
\max\{d_G(x), d_G(y)\} \ge \bhn(G) + 1
\]
for every pair of vertices $x, y \in V(G)$ with $d_G(x, y) = 2$, then $G$ is $k$-leaf-connected.
\end{theorem}

Both hypotheses in Theorem~\ref{thm:main-kleaf} are best possible for every $k \ge 2$. Connectivity $k + 1$ cannot be weakened to $k$, as $(K_1 \cup K_{n-k-1}) \vee K_k$ ($n \ge k + 5$) is $k$-connected with $\bhn = 3$ and $\max\{d(x), d(y)\} = n - 2$ for every pair at distance $2$, yet cannot realize $V(K_k)$. Likewise, $+1$ cannot be reduced to $0$, as $K_{t,t}$ ($t \ge k + 1$) is $(k+1)$-connected with $\bhn = t$ and $d(v) = t$ for all $v$, yet no spanning tree realizes $k$ vertices chosen from one partite set (otherwise all $t$ vertices in the opposite class would have tree degree at least $2$, forcing at least $2t$ edges). Moreover, Theorem~\ref{thm:main-kleaf} is strictly stronger than both the Ore-type bound $\sigma_2(G) \ge 2\bhn(G) + 1$ and the corresponding maximum-degree bound over all nonadjacent pairs: for $t \ge 2k + 3$, adjoining two vertices $v_1, v_2$ to disjoint $(k+1)$-subsets of one partite set of $K_{t,t}$ inside $K_{t,t} \vee K_3$ produces a $(k+1)$-connected graph with $\bhn = t + 2$, $d(v_1) = d(v_2) = k + 1$, $d(v_1, v_2) = 4$, and $d(u) \ge t + 3 = \bhn + 1$ for all $u \notin \{v_1, v_2\}$, so Theorem~\ref{thm:main-kleaf} applies even though $\max\{d(v_1), d(v_2)\} = k + 1 < \bhn + 1$ and $\sigma_2 = 2k + 2 < 2\bhn + 1$.

Together with Lemma~\ref{lem:conn-bhn}, Theorem~\ref{thm:main-kleaf} immediately yields sharp Ore-type and Dirac-type conditions for $k$-leaf-connectedness, extending the results of Li and Liu \cite{LiLiu2026} and Zhou et al.\ \cite{Zhou2024} from $k = 2$ to all $k \ge 2$.

\begin{corollary}
\label{cor:dirac-kleaf}
Let $k \ge 2$ be an integer, and let $G$ be a graph of order $n \ge k + 1$. Then $G$ is $k$-leaf-connected if any of the following holds:
\begin{enumerate}[\upshape(i)]
\item $G$ is $(k+1)$-connected and $\sigma_2(G) \ge 2\bhn(G) + 1$,
\item $G$ is $(k+1)$-connected and $\delta(G) \ge \bhn(G) + 1$,
\item $\delta(G) \ge \bhn(G) + k - 1$.
\end{enumerate}
\end{corollary}

Here $K_{t,t}$ ($t \ge k + 1$) shows that Corollary~\ref{cor:dirac-kleaf}(i) and (ii) are sharp, while $(K_m \cup K_m) \vee K_k$ ($m \ge 1$), which has $\bhn = m + 1$, $\delta = m + k - 1 = \bhn + k - 2$, and cannot realize $V(K_k)$, shows that (iii) is also sharp. Notice also that Corollary~\ref{cor:dirac-kleaf}(i) improves the bound $\sigma_2(G) \ge n + 1$ of Egawa et al.\ \cite{Egawa2008} whenever $\bhn(G) \le \lfloor n/2 \rfloor$.

In fact, our proof of Theorem~\ref{thm:main-kleaf} shows that for every $k$-subset $S \subseteq V(G)$, the graph $G - S$ admits a spanning tree with the minimum possible number of leaves whose entire leaf set matches into $S$ (Propositions~\ref{prop:traceable-core} and \ref{prop:branching-core}). Applying this stronger conclusion to $G \vee K_k$ yields in a few lines a sharp bipartite-hole analogue of the theorem of Broersma and Tuinstra \cite{Broersma1998}.

\begin{theorem}
\label{thm:main-kended}
Let $k \ge 2$ be an integer, and let $G$ be a connected graph of order at least $2$. If
\[
\max\{d_G(u), d_G(v)\} \ge \bhn(G) - k + 1
\]
for every pair of distinct nonadjacent vertices $u, v \in V(G)$, then $G$ has a spanning tree with at most $k$ leaves.
\end{theorem}

\begin{corollary}
\label{cor:dirac-kended}
Let $k \ge 2$ be an integer, and let $G$ be a connected graph of order at least $2$. If $\sigma_2(G) \ge 2\bhn(G) - 2k + 1$, or in particular $\delta(G) \ge \bhn(G) - k + 1$, then $G$ has a spanning tree with at most $k$ leaves.
\end{corollary}

Theorem~\ref{thm:main-kended} and Corollary~\ref{cor:dirac-kended} are both sharp for every $k \ge 2$: for $t \ge 1$, $K_{t, t+k}$ is connected with $\bhn = t + k$, $\delta = t = \bhn - k$, and $\sigma_2 = 2t = 2\bhn - 2k$, yet any spanning tree with $\ell$ leaves in its larger partite set has at least $\ell + 2(t + k - \ell) = 2t + 2k - \ell$ edges, forcing $\ell \ge k + 1$. Note also that unlike Theorem~\ref{thm:main-kleaf}, the hypothesis of Theorem~\ref{thm:main-kended} cannot be restricted to pairs at distance $2$: attaching $k + 1$ pendant vertices to $k + 1$ distinct vertices of a clique $K_m$ ($m \ge 2k + 4$) gives a connected graph with $\bhn = 2k + 3$ whose only vertices of degree less than $m - 1$ are the $k + 1$ pendant vertices, which lie at pairwise distance $3$, yet every spanning tree has at least $k + 1$ leaves. In particular, for $k = 2$, Theorem~\ref{thm:main-kended} shows that every connected graph $G$ with $\max\{d_G(u), d_G(v)\} \ge \bhn(G) - 1$ for all nonadjacent $u, v$ (and hence every connected graph with $\sigma_2(G) \ge 2\bhn(G) - 3$) is traceable, sharpening the bound $\sigma_2(G) \ge 2\bhn(G) - 2$ of Li and Liu \cite[Corollary 1.8]{LiLiu2026}.

The rest of the paper is organized as follows. Section~\ref{sec:prelim} records elementary properties of $\bhn(G)$ and reduces realizing a prescribed leaf set $S$ to matching the leaves of a spanning tree of $G - S$ into $S$. Section~\ref{sec:rotations} develops our path-rotation lemmas. Section~\ref{sec:main-proof} proves that every core $G - S$ has a minimum-leaf spanning tree whose leaves match into $S$ under the Fan-type distance-$2$ hypothesis, and deduces Theorems~\ref{thm:main-kleaf} and \ref{thm:main-kended} together with Corollaries~\ref{cor:dirac-kleaf} and \ref{cor:dirac-kended}.

%% ============================================================================
\section{Preliminaries}
\label{sec:prelim}

By a \emph{positive split} of an integer $b \ge 2$, we mean an ordered pair $(s, t)$ of positive integers with $s + t = b$. We collect several elementary properties of $\bhn(G)$.

\begin{lemma}
\label{lem:bhn-basic}
Let $G$ be a graph of order $n$.
\begin{enumerate}[\upshape(i)]
\item If $G$ contains an $(s,t)$-hole for every positive split $(s,t)$ of an integer $b \ge 2$, then $\bhn(G) \ge b$. Moreover, if such holes lie inside $D \subseteq V(G)$ and $W \subseteq V(G) \setminus D$ is an independent set anticomplete to $D$, then $D \cup W$ contains a $(p,q)$-hole for every positive split $(p,q)$ of $b + |W|$.
\item If $G'$ is obtained from $G$ by adding edges or taking a nonempty induced subgraph, then $\bhn(G') \le \bhn(G)$. For every graph $H$ and integer $c \ge 1$, $\bhn(H \vee K_c) = \bhn(H)$.
\item $\bhn(G) = 1$ iff $G$ is complete, and $K_n$ is $k$-leaf-connected for all $n \ge k + 1$ ($k \ge 2$).
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The first claim is immediate from Definition~\ref{def:bhn}. For the second, given a positive split $(p,q)$ of $b + |W|$, pick a positive split $(s,t)$ of $b$ with $s \le p$ and $t \le q$. Partitioning $W$ into parts of sizes $p - s$ and $q - t$ and adjoining them to an $(s,t)$-hole in $D$ gives a $(p,q)$-hole in $D \cup W$.

(ii) Adding edges or restricting to a nonempty induced subgraph creates no new bipartite holes, so $\bhn(G') \le \bhn(G)$. Universal vertices cannot lie in any $(s,t)$-hole, giving $\bhn(H \vee K_c) = \bhn(H)$.

(iii) Clearly $\bhn(G) = 1$ iff $G$ has no $(1,1)$-hole, i.e., $G$ is complete. For $S \subseteq V(K_n)$ with $|S| = k \le n - 1$, $S$ is realized by a star if $n = k + 1$, and by attaching two vertices of $S$ to the ends of a Hamilton path of $K_n - S$ and the rest to any vertex on it if $n \ge k + 2$.
\end{proof}

\begin{lemma}
\label{lem:conn-bhn}
For every noncomplete graph $G$, $\kappa(G) \ge \delta(G) + 2 - \bhn(G)$.
\end{lemma}

\begin{proof}
Since $G$ is noncomplete, $G$ has a separating set $X \subseteq V(G)$ of size $\kappa(G)$ (with $X = \emptyset$ if $G$ is disconnected). Every vertex of $G - X$ has at least $\delta(G) - \kappa(G)$ neighbors in its own component, so each component of $G - X$ has order at least $m = \delta(G) - \kappa(G) + 1 \ge 1$. Any two components of $G - X$ therefore form an $(s,t)$-hole for every positive split $(s,t)$ of $m + 1$, and Lemma~\ref{lem:bhn-basic}(i) yields $\bhn(G) \ge m + 1 = \delta(G) - \kappa(G) + 2$.
\end{proof}

For a tree $T$, let $L(T)$ denote its set of leaves. For a $k$-subset $S \subseteq V(G)$, we call the vertices of $S$ \emph{terminals} and $H = G - S$ the \emph{core}. By a \emph{matching of $L \subseteq V(H)$ into $S$ in $G$}, we mean a set of $|L|$ pairwise vertex-disjoint edges of $G$ joining each vertex of $L$ to a distinct terminal in $S$.

\begin{lemma}
\label{lem:core-matching}
Let $G$ be a graph, let $S \subseteq V(G)$ have $|S| = k \ge 2$, and set $H = G - S$. Suppose $|V(H)| \ge 2$ and $|N_G(s) \cap V(H)| \ge 1$ for every $s \in S$. Then $G$ realizes $S$ iff $H$ is connected and admits a spanning tree $T$ such that $L(T)$ has a matching into $S$ in $G$.
\end{lemma}

\begin{proof}
\emph{Necessity.} Suppose $T^*$ is a spanning tree of $G$ with $L(T^*) = S$. Since $|V(H)| \ge 2$, deleting the leaf set $S$ from $T^*$ leaves a spanning tree $T = T^* - S$ of $H$, so $H$ is connected. Every $u \in L(T)$ has $d_T(u) = 1$ and $d_{T^*}(u) \ge 2$, and hence has a neighbor in $S$ in $T^*$. Since each $s \in S$ has $d_{T^*}(s) = 1$, choosing one such $T^*$-edge for each $u \in L(T)$ yields a matching of $L(T)$ into $S$.

\emph{Sufficiency.} Let $T$ be a spanning tree of $H$ and $M$ a matching of $L(T)$ into $S$ in $G$. Form $T^*$ from $T$ by adding $M$ and joining each $M$-unmatched vertex $s \in S$ to one neighbor in $V(H)$ (as $|N_G(s) \cap V(H)| \ge 1$). Since each vertex of $S$ is attached to $T$ by a single edge, $T^*$ is a spanning tree of $G$ with $d_{T^*}(s) = 1$ for all $s \in S$. Moreover, as $|V(H)| \ge 2$, every $u \in L(T)$ has $d_T(u) = 1$ and gains an edge of $M$, while every $v \in V(H) \setminus L(T)$ already satisfies $d_T(v) \ge 2$. Thus $d_{T^*}(x) \ge 2$ for all $x \in V(H)$, giving $L(T^*) = S$.
\end{proof}

%% ============================================================================
\section{Path-rotation lemmas}
\label{sec:rotations}

Given an ordered path $P = z_1, \dots, z_m$ ($m \ge 2$) in a graph $K$ with $z_m z_i \in E(K)$ ($1 \le i \le m - 1$), \emph{rotating} the free end $z_m$ at $z_i$ produces the path $z_1, \dots, z_i, z_m, z_{m-1}, \dots, z_{i+1}$ on $V(P)$ with $z_1$ fixed and new free end $z_{i+1}$ (leaving $P$ unchanged if $i = m - 1$), cutting at most the single edge $z_i z_{i+1}$ of $P$ (see Figure~\ref{fig:path-rotation}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
    scale=0.94,
    transform shape,
    >=latex,
    vtx/.style={circle, fill=black, inner sep=1.7pt},
    open/.style={circle, draw=black, fill=white, thick, inner sep=1.9pt},
    lbl/.style={font=\footnotesize},
    arr/.style={-latex}
]

%% ==================== Panel (a): Before rotation ====================
\begin{scope}[shift={(0,0)}]
  \node[vtx, label={[lbl]below:$z_1$}] (z1) at (0.0, 0.0) {};
  \node[lbl] at (0.95, 0.0) {$\cdots$};
  \node[vtx, label={[lbl]below:$z_i$}] (zi) at (1.85, 0.0) {};
  \node[vtx, label={[lbl]below:$z_{i+1}$}] (zi1) at (3.45, 0.0) {};
  \node[lbl] at (4.35, 0.0) {$\cdots$};
  \node[vtx, label={[lbl]below:$z_{m-1}$}] (zm1) at (5.25, 0.0) {};
  \node[open, label={[lbl]below:$z_m$}] (zm) at (6.30, 0.0) {};

  \draw[very thick, black] (z1) -- (0.62, 0.0);
  \draw[very thick, black, arr] (1.28, 0.0) -- (1.65, 0.0);
  \draw[very thick, black] (1.58, 0.0) -- (zi);

  \draw[very thick, black] (zi1) -- (4.02, 0.0);
  \draw[very thick, black] (4.68, 0.0) -- (zm1);
  \draw[very thick, black, arr] (zm1) -- (5.86, 0.0);
  \draw[very thick, black] (5.78, 0.0) -- (zm);

  \draw[dashed, red!75!black, very thick] (zi) -- (zi1);
  \draw[red!75!black, thick] (2.56, -0.13) -- (2.74, 0.13);
  \draw[red!75!black, thick] (2.56, 0.13) -- (2.74, -0.13);
  \node[lbl, text=red!75!black] at (2.82, 0.30) {cut $z_i z_{i+1}$};

  \draw[dashed, blue!70!black, thick] (zi) .. controls (1.85, 1.45) and (6.30, 1.45) ..
    node[lbl, above, text=blue!70!black] {$z_m z_i \in E(K)$} (zm);

  \node[font=\small] at (3.15, -0.98) {(a) Before rotation (free end $z_m$)};
\end{scope}

%% ==================== Panel (b): After rotation ====================
\begin{scope}[shift={(8.15,0)}]
  \node[vtx, label={[lbl]below:$z_1$}] (bz1) at (0.0, 0.0) {};
  \node[lbl] at (0.95, 0.0) {$\cdots$};
  \node[vtx, label={[lbl]below:$z_i$}] (bzi) at (1.85, 0.0) {};
  \node[open, label={[lbl]below:$z_{i+1}$}] (bzi1) at (3.45, 0.0) {};
  \node[lbl] at (4.35, 0.0) {$\cdots$};
  \node[vtx, label={[lbl]below:$z_{m-1}$}] (bzm1) at (5.25, 0.0) {};
  \node[vtx, label={[lbl]below:$z_m$}] (bzm) at (6.30, 0.0) {};

  \draw[very thick, black] (bz1) -- (0.62, 0.0);
  \draw[very thick, black, arr] (1.28, 0.0) -- (1.65, 0.0);
  \draw[very thick, black] (1.58, 0.0) -- (bzi);

  \draw[very thick, blue!70!black] (bzi) .. controls (1.85, 1.45) and (6.30, 1.45) ..
    node[pos=0.5, lbl, above=2pt, text=blue!70!black] {add $z_m z_i$} (bzm);
  \draw[very thick, blue!70!black, arr] (3.98, 1.09) -- (4.20, 1.09);

  \draw[very thick, black, arr] (bzm) -- (5.69, 0.0);
  \draw[very thick, black] (5.77, 0.0) -- (bzm1);
  \draw[very thick, black] (bzm1) -- (4.68, 0.0);
  \draw[very thick, black, arr] (4.02, 0.0) -- (3.65, 0.0);
  \draw[very thick, black] (3.72, 0.0) -- (bzi1);

  \node[font=\small] at (3.15, -0.98) {(b) After rotation (new free end $z_{i+1}$)};
\end{scope}

\end{tikzpicture}
\caption{Rotating the free end $z_m$ of $P$ at $z_i$ ($1 \le i \le m - 2$), keeping $z_1$ fixed and reversing the suffix $z_{i+1}, \dots, z_m$.}
\label{fig:path-rotation}
\end{figure}

Restricting rotations so that no edge of a given subset $M \subseteq E(P)$ is cut yields the following lemma.

\begin{lemma}
\label{lem:path-holes}
Let $K$ be an induced subgraph of a graph $J$ with $|V(K)| \ge 3$, let $P$ be a spanning $(x,y)$-path of $K$, and let $M \subseteq E(P)$. Suppose that $K$ has no Hamilton cycle containing $M$. Let $E$ be the set of all ends of spanning paths of $K$ containing $M$, let $E_x \subseteq E$ be the set of vertices $z$ for which $K$ has a spanning $(x,z)$-path containing $M$, and let $Z \subseteq V(J) \setminus V(K)$ be anticomplete to $E_x$ in $J$. If $d_K(x) > |M|$ and
\[
d = \min\{d_K(y) - |M|,\ d_K(x) - |M| + |Z|\} \ge 1,
\]
then $E \cup Z$ contains an $(s,t)$-hole in $J$ for every positive split $(s,t)$ of $d + 1$.
\end{lemma}

\begin{proof}
Write $P = v_1, \dots, v_m$ with $x = v_1$, $y = v_m$, and $e_i = v_i v_{i+1}$ ($1 \le i \le m - 1$). \textcolor{red}{Note that the two ends of any spanning path of $K$ containing $M$ are nonadjacent in $J$ (as $K$ is induced and has no Hamilton cycle containing $M$).} In particular, $xy \notin E(K)$, so $N_K(x), N_K(y) \subseteq \{v_2, \dots, v_{m-1}\}$. Fix a positive split $(s, t)$ of $d + 1$ (so $s \le d$). Since $|M|$ edges of $P$ lie in $M$, at least $d_K(x) - |M| \ge 1$ indices $i \in \{2, \dots, m - 1\}$ satisfy $x v_i \in E(K)$ and $e_{i-1} \notin M$. Let $A$ consist of the smallest $s$ such indices (or all of them if fewer than $s$ exist), and set $l = \max A \le m - 1$. Then $|A| \le s$ and $|A| + |Z| \ge s$. Define
\[
B = \{j \in \{l, \dots, m - 1\} : y v_j \in E(K) \text{ and } e_j \notin M\}.
\]

\medskip
\noindent\emph{Case 1: $|B| \ge t$.}
Set $X_1 = \{v_{i-1} : i \in A\}$ and $Y_1 = \{v_{j+1} : j \in B\}$. These sets are disjoint since $i - 1 \le l - 1 < l + 1 \le j + 1$. For each $j \in B$, rotating $y = v_m$ at $v_j$ cuts at most $e_j \notin M$ and gives the spanning path $P_j = v_1, \dots, v_j, v_m, v_{m-1}, \dots, v_{j+1}$ containing $M$, so $v_{j+1} \in E_x \subseteq E$. For any $i \in A$ and $j \in B$ (so $2 \le i \le l \le j$), rotating $x = v_1$ at $v_i$ on $P_j$ with $v_{j+1}$ fixed cuts at most $e_{i-1} \notin M$ and exposes $v_{i-1}$ opposite $v_{j+1}$. Thus $X_1 \subseteq E$ and $[X_1, Y_1] = \emptyset$. Since $[Z, E_x] = \emptyset$, we obtain $[X_1 \cup Z, Y_1] = \emptyset$ with $|X_1 \cup Z| = |A| + |Z| \ge s$ and $|Y_1| = |B| \ge t$, yielding an $(s,t)$-hole in $E \cup Z$.

\medskip
\noindent\emph{Case 2: $|B| \le t - 1$.}
Define
\begin{align*}
C &= \{j \in \{2, \dots, l - 1\} : y v_j \in E(K),\ e_j \notin M\},\\
D &= \{i \in \{l + 1, \dots, m - 1\} : x v_i \in E(K),\ e_i \notin M\}.
\end{align*}
At least $d_K(y) - |M|$ neighbors $v_j$ of $y$ have $e_j \notin M$, so $|C| \ge d_K(y) - |M| - |B| \ge d - (t - 1) = s \ge 1$. Likewise, by the choice of $A$ and $l = \max A$, every neighbor $v_i$ of $x$ outside $A \cup D$ either has $2 \le i \le l - 1$ with $e_{i-1} \in M$, or has $l + 1 \le i \le m - 1$ with $e_i \in M$. Since these edges of $M$ have distinct indices ($\le l - 2$ versus $\ge l + 1$), at most $|M|$ neighbors of $x$ lie outside $A \cup D$, giving $|A| + |D| \ge d_K(x) - |M|$.

Set $X_2 = \{v_{j+1} : j \in C\}$ and $Y_2 = \{x\} \cup \{v_{i+1} : i \in D\}$, which are disjoint as $1 < 3 \le j + 1 \le l < l + 2 \le i + 1$. For each $j \in C$, rotating $y$ at $v_j$ yields the spanning path $P_j = v_1, \dots, v_j, v_m, v_{m-1}, \dots, v_{j+1}$ containing $M$, placing $v_{j+1} \in E_x \subseteq E$ and ensuring $x v_{j+1} \notin E(J)$. For any $j \in C$ and $i \in D$ (so $j + 2 \le l + 1 \le i \le m - 1$), $v_{i+1}$ immediately precedes $v_i$ from $x = v_1$ along $P_j$, so rotating $x$ at $v_i$ on $P_j$ with $v_{j+1}$ fixed cuts only $e_i \notin M$ and exposes $v_{i+1}$ opposite $v_{j+1}$. Since $C \ne \emptyset$, it follows that $Y_2 \subseteq E$ and $[X_2, Y_2] = \emptyset$. As $[Z, E_x] = \emptyset$, we have $[X_2, Y_2 \cup Z] = \emptyset$ with $|X_2| = |C| \ge s$ and $|Y_2 \cup Z| = 1 + |D| + |Z| \ge 1 + d_K(x) - |M| - |A| + |Z| \ge 1 + d - s = t$, again yielding an $(s,t)$-hole in $E \cup Z$.
\end{proof}

Taking $J = K$ and $Z = \emptyset$ in Lemma~\ref{lem:path-holes} yields the following corollary.

\begin{corollary}
\label{cor:protected-cycle}
Let $K$ be a graph with $|V(K)| \ge 3$, let $P$ be a spanning $(x,y)$-path of $K$ with $xy \notin E(K)$, and let $M \subseteq E(P)$. If $d_K(x), d_K(y) \ge \bhn(K) + |M|$, then $K$ has a Hamilton cycle containing $M$.
\end{corollary}

\begin{proof}
Since $xy \notin E(K)$, Lemma~\ref{lem:bhn-basic}(iii) gives $\bhn(K) \ge 2$. Hence $d_K(x) > |M|$ and $d = \min\{d_K(x), d_K(y)\} - |M| \ge \bhn(K) \ge 2$. If $K$ had no Hamilton cycle containing $M$, then Lemma~\ref{lem:path-holes} (with $J = K$ and $Z = \emptyset$) would produce an $(s,t)$-hole in $K$ for every positive split $(s,t)$ of $d + 1$, and Lemma~\ref{lem:bhn-basic}(i) would yield $\bhn(K) \ge d + 1 \ge \bhn(K) + 1$, a contradiction.
\end{proof}

\begin{lemma}
\label{lem:clique-ends}
Let $P = z_1, \dots, z_m$ ($m \ge 2$) be a spanning path of a graph $K$, and let $U$ be the set of free ends of all paths obtained from $P$ by zero or more rotations in $K$ with $z_1$ fixed. If $U$ is a clique in $K$, then there exists $1 \le r \le m - 1$ such that $U = \{z_{r+1}, \dots, z_m\}$, every such path begins with $z_1, \dots, z_r$, and $N_K(U) = \{z_r\}$.
\end{lemma}

\begin{proof}
Since $z_1$ stays fixed and $m \ge 2$, we have $z_1 \notin U$ and $z_m \in U$. For any $z_i \in U$ with $1 \le i \le m - 1$, since $U$ is a clique we have $z_m z_i \in E(K)$, so rotating $P$ at $z_i$ yields $z_{i+1} \in U$. Hence $U = \{z_{r+1}, \dots, z_m\}$ for some $1 \le r \le m - 1$.

Starting from $P$, on any such path beginning with $z_1, \dots, z_r$, rotating at $z_i$ ($1 \le i < r$) would produce the free end $z_{i+1} \notin U$, which is impossible, whereas any other rotation leaves $z_1, \dots, z_r$ unchanged. Thus every such path begins with $z_1, \dots, z_r$. Consequently, for any $u \in U$, taking such a path ending at $u$ shows that $u$ has no neighbor in $\{z_1, \dots, z_{r-1}\}$, as otherwise rotating at that neighbor would again yield a free end outside $U$. Since $V(K) \setminus U = \{z_1, \dots, z_r\}$ and $z_r z_{r+1} \in E(P)$, it follows that $N_K(U) = \{z_r\}$.
\end{proof}

\begin{lemma}
\label{lem:endpoint-sat}
Let $K$ be a graph with $|V(K)| \ge 3$, and let $A \subseteq \{v \in V(K) : d_K(v) \ge \bhn(K) + 1\}$. Adding all missing edges inside $A$ does not change the set of unordered pairs of vertices that occur as the ends of a spanning path of $K$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:bhn-basic}(ii), adding an edge never increases $\bhn$ and never decreases vertex degrees, so the condition $A \subseteq \{v : d(v) \ge \bhn + 1\}$ persists after each edge addition. It therefore suffices to check adding a single missing edge $xy$ with $x, y \in A$. Suppose for contradiction that $K + xy$ has a spanning $(p,q)$-path $Q$ while $K$ has no spanning $(p,q)$-path. Then $xy \in E(Q)$. Since $|V(K)| \ge 3$, the ends $p, q$ of $Q$ are nonadjacent along $Q$, so $pq \notin E(Q)$ and $\{p, q\} \ne \{x, y\}$.

Let $K'$ be obtained from $K$ by adding the edge $pq$ if $pq \notin E(K)$. Then $xy \notin E(K')$, and Lemma~\ref{lem:bhn-basic}(ii) gives $\bhn(K') \le \bhn(K)$. Adding $pq$ to $Q$ forms a Hamilton cycle $Q + pq$ containing both $pq$ and $xy$, and deleting $xy$ from this cycle yields a spanning $(x,y)$-path $P = (Q + pq) - xy$ of $K'$ containing $pq$. Since
\[
\min\{d_{K'}(x), d_{K'}(y)\} \ge \min\{d_K(x), d_K(y)\} \ge \bhn(K) + 1 \ge \bhn(K') + 1,
\]
Corollary~\ref{cor:protected-cycle} (with $M = \{pq\}$) yields a Hamilton cycle $C$ of $K'$ containing $pq$. Deleting $pq$ from $C$ then produces a spanning $(p,q)$-path $C - pq$ of $K$, a contradiction.
\end{proof}

%% ============================================================================
\section{Proofs of the main results}
\label{sec:main-proof}

Throughout this section, let $k \ge 2$ be an integer, let $G$ be a $(k+1)$-connected graph satisfying
\begin{equation}
\label{eq:fan-deg}
\max\{d_G(x), d_G(y)\} \ge \bhn(G) + 1 \qquad \text{for all } x, y \in V(G) \text{ with } d_G(x, y) = 2,
\end{equation}
and let $S \subseteq V(G)$ have $|S| = k$. Put $H = G - S$, $a = \bhn(G)$, and $F_s = G[V(H) \cup \{s\}]$ for each $s \in S$. Call a vertex $v \in V(G)$ \emph{low} if $d_G(v) \le a$ and \emph{high} if $d_G(v) \ge a + 1$. By \eqref{eq:fan-deg}, any two distinct low vertices with a common neighbor in $G$ are adjacent. Consequently, every connected component of the subgraph induced by the low vertices is a clique (a shortest path of length $2$ in a component would be shorted by an edge), and distinct low cliques have pairwise disjoint neighborhoods in $G$. Since $\kappa(G) \ge k + 1$, every vertex of $G$ has degree at least $k + 1 \ge 3$, the core $H$ is connected with $|V(H)| \ge 2$, and each $F_s = G - (S \setminus \{s\})$ is $2$-connected. In particular, $d_H(s) \ge 2$ for every $s \in S$.

Under \eqref{eq:fan-deg}, all low free ends reached by rotating a spanning path stay inside a single low clique.

\begin{lemma}
\label{lem:low-ends}
Let $K$ be an induced subgraph of $G$ with a spanning path $P = z_1, \dots, z_m$ ($m \ge 2$), and let $U$ be the set of free ends of all paths obtained from $P$ by zero or more rotations in $K$ with $z_1$ fixed. If every vertex of $U$ is low in $G$, then $U$ is a clique in $K$, there exists $1 \le r \le m - 1$ such that $U = \{z_{r+1}, \dots, z_m\}$ and $N_K(U) = \{z_r\}$, and for every $u \in U$ the graph $K[U \cup \{z_r\}]$ has a spanning $(z_r, u)$-path.
\end{lemma}

\begin{proof}
In each single rotation replacing a free end $w$ by a distinct free end $w'$ at a pivot $v$, both $w$ and $w'$ are low neighbors of $v$ in $G$, so $ww' \in E(G)$ by \eqref{eq:fan-deg}. Hence all of $U$ lies in a single low clique of $G$, which means $U$ is a clique in $K$. By Lemma~\ref{lem:clique-ends}, there exists $1 \le r \le m - 1$ such that $U = \{z_{r+1}, \dots, z_m\}$, $N_K(U) = \{z_r\}$, and every such rotated path begins with $z_1, \dots, z_r$. Deleting $z_1, \dots, z_{r-1}$ from a rotated path ending at $u \in U$ yields a spanning $(z_r, u)$-path of $K[U \cup \{z_r\}]$.
\end{proof}

Next we record an endpoint lemma for paths accompanied by an independent set of matched off-path leaves.

\begin{lemma}
\label{lem:hall-path-ends}
Let $K$ be an induced subgraph of $H$ with $|V(K)| \ge 3$ that has a spanning path and no Hamilton cycle, and suppose that the set $E$ of all ends of spanning paths of $K$ satisfies $N_H(E) \subseteq V(K)$. Let $L \subseteq V(H) \setminus V(K)$ be an independent set in $H$ that admits a matching into $S$ in $G$. If $L \cup \{x, y\}$ admits no matching into $S$ in $G$ for every spanning $(x,y)$-path of $K$, then no spanning path of $K$ has both ends high in $G$.
\end{lemma}

\begin{proof}
Suppose for contradiction that $K$ has a spanning $(x,y)$-path with $d_G(x), d_G(y) \ge a + 1$, and put $\ell = |L|$. Note that $d_K(x), d_K(y) \ge 1$ as $|V(K)| \ge 3$, and every neighbor of $x$ or $y$ in $G$ lies in $V(K) \cup S$ since $N_H(E) \subseteq V(K)$.

\medskip
\noindent\emph{Case 1: $|N_G(x) \cap S| \le \ell + 1$ and $|N_G(y) \cap S| \le \ell + 1$.}
Then $d = \min\{d_K(x), d_K(y)\} \ge \max\{1, a - \ell\}$. Applying Lemma~\ref{lem:path-holes} (with $J = G$, $M = \emptyset$, $Z = \emptyset$) produces all positive splits of $d + 1$ inside $E$. Since $L$ is independent in $G$ and anticomplete to $E$, Lemma~\ref{lem:bhn-basic}(i) yields $a \ge d + 1 + \ell \ge a + 1$, a contradiction.

\medskip
\noindent\emph{Case 2: $\max\{|N_G(x) \cap S|, |N_G(y) \cap S|\} \ge \ell + 2$.}
By symmetry, assume $|N_G(x) \cap S| \ge \ell + 2$. Fix a matching $M_L$ of $L$ into $S$ in $G$. In the bipartite graph between $S$ and $L$, orient edges of $M_L$ from $L$ to $S$ and all other edges from $S$ to $L$. Starting from all $M_L$-unmatched terminals in $S$, follow all directed paths, let $D \subseteq S$ be the set of reached terminals (including the starting ones), and let $W \subseteq L$ be the set of unreached vertices of $L$. Since each matched terminal in $S$ has only its matching edge as an incoming arc and every vertex of $L$ is matched by $M_L$, a vertex of $L$ is reached iff its mate in $S$ is reached. Thus $M_L$ pairs $W$ bijectively with $S \setminus D$, and $[D, W] = \emptyset$ (any edge from $D$ to $W$ would be unmatched and hence reach its endpoint in $W$). Putting $w = |W|$, we have $|S \setminus D| = w$ and $|D| = k - w$.

Let $E_x$ be the set of vertices $y'$ for which $K$ has a spanning $(x, y')$-path. No $y' \in E_x$ has a neighbor in $D$: otherwise, taking a shortest (hence simple) directed path from an $M_L$-unmatched terminal to that neighbor and appending the edge to $y'$ gives an alternating path whose edge exchange augments $M_L$ to a matching covering $L \cup \{y'\}$ using $\ell + 1$ terminals, leaving at least one of the $\ge \ell + 2$ terminal neighbors of $x$ free to match $x$, contrary to hypothesis. In particular, $y \in E_x$ has all its terminal neighbors in $S \setminus D$, giving
\[
d_K(y) \ge d_G(y) - |S \setminus D| \ge a + 1 - w, \qquad
d_K(x) + |D| \ge (a + 1 - k) + (k - w) = a + 1 - w.
\]
Hence $d = \min\{d_K(y), d_K(x) + |D|\} \ge \max\{1, a + 1 - w\}$. Lemma~\ref{lem:path-holes} (with $J = G$, $M = \emptyset$, $Z = D$) produces all positive splits of $d + 1$ inside $E \cup D$. Because $W \subseteq L$ is independent in $G$, disjoint from $E \cup D$, and anticomplete to both $E$ and $D$, Lemma~\ref{lem:bhn-basic}(i) gives $a \ge d + 1 + w \ge a + 2$, again a contradiction.
\end{proof}

Let $h \ge 2$ denote the minimum number of leaves over all spanning trees of $H$. We now show without any prior bound on $h$ that $H$ admits an $h$-leaf spanning tree whose entire leaf set matches into $S$ in $G$. We first resolve the traceable case $h = 2$.

\begin{proposition}
\label{prop:traceable-core}
If $h = 2$, then $H$ has a spanning path whose two ends match to distinct terminals in $S$ in $G$.
\end{proposition}

\begin{proof}
Suppose for contradiction that no spanning path of $H$ has its two ends matched into $S$. If $|V(H)| = 2$, then every terminal sees both vertices of $H$ (as $d_H(s) \ge 2$) and the conclusion holds, so $|V(H)| \ge 3$. Call a terminal $s \in S$ a \emph{possible start} if $F_s$ has a spanning path starting at $s$ (equivalently, $s$ sees an end of some spanning path of $H$).

First, some possible start exists. Otherwise, the set $E$ of all ends of spanning paths of $H$ satisfies $[E, S] = \emptyset$. In particular, $H$ has no Hamilton cycle (otherwise $E = V(H)$, contradicting $d_H(s) \ge 2$). Lemma~\ref{lem:hall-path-ends} (with $K = H$ and $L = \emptyset$) implies that no spanning path of $H$ has two high ends. Fixing a high end of a spanning path of $H$ if one exists, or either end of any spanning path otherwise, every free end obtained by rotations in $H$ is low. Lemma~\ref{lem:low-ends} yields a nonempty set $U \subseteq E$ with $|N_H(U)| = 1$. Since $[U, S] = \emptyset$, deleting $N_H(U)$ separates $U$ from $S$ in $G$, contradicting $\kappa(G) \ge 3$.

Next, we claim that for every possible start $s \in S$, every terminal $t \in S \setminus \{s\}$ is low in $G$. Put $B_s = N_G(S \setminus \{s\}) \cap V(H)$, so $|B_s| \ge 2$, and no spanning path of $F_s$ starting at $s$ ends in $B_s$. Notice that $F_s$ has a spanning path starting at $s$ and ending at some high vertex $y \in V(H) \setminus B_s$: otherwise, fixing $s$ on a spanning path of $F_s$ and rotating gives a nonempty set $U \subseteq V(H) \setminus B_s$ with $|N_{F_s}(U)| = 1$ by Lemma~\ref{lem:low-ends}, and deleting $N_{F_s}(U)$ separates $U$ from $\{s\} \cup B_s$, contradicting the $2$-connectivity of $F_s$. Now suppose some $t \in S \setminus \{s\}$ is high ($d_G(t) \ge a + 1$). Let $G'$ be obtained from $G$ by adding the edge $ts$ if $ts \notin E(G)$, and set $K = G'[V(H) \cup \{s, t\}]$. Prepending $ts$ to the spanning $(s, y)$-path of $F_s$ yields a spanning $(t, y)$-path of $K$ containing $M = \{ts\}$. There is no Hamilton cycle of $K$ containing $ts$, since deleting $s$ and $t$ would leave a spanning path of $H$ whose ends see $s$ and $t$ in $G$. Every spanning $(t, y')$-path of $K$ containing $ts$ begins with $t, s$, so $y'$ ends a spanning path of $F_s$ starting at $s$, hence $y' \notin B_s$, and therefore $y'$ is anticomplete in $G'$ to $Z = S \setminus \{s, t\}$. We have $d_K(t) = 1 + d_H(t) \ge 3 > 1 = |M|$, $d_K(y) = d_G(y) \ge a + 1$, and $d_K(t) + |Z| = 1 + d_H(t) + |Z| \ge d_G(t) \ge a + 1$. Thus $\min\{d_K(y) - 1,\ d_K(t) - 1 + |Z|\} \ge a \ge 1$. Applying Lemma~\ref{lem:path-holes} to $K$ inside $G'$ and Lemma~\ref{lem:bhn-basic}(i)–(ii) yields $a = \bhn(G) \ge \bhn(G') \ge a + 1$, a contradiction. This proves the claim.

Now fix a possible start $s \in S$, write $B = B_s$, and take a spanning $(s, y)$-path $P$ of $F_s$ ending at a high vertex $y \in V(H) \setminus B$. Set $R = V(H) \setminus B$ and $A = \{v \in R : v \text{ is high}\}$, so $y \in A$. Every $v \in A$ misses $S \setminus \{s\}$ and hence satisfies $d_{F_s}(v) = d_G(v) \ge a + 1 \ge \bhn(F_s) + 1$ by Lemma~\ref{lem:bhn-basic}(ii). Form $F^+$ from $F_s$ by adding all missing edges inside $A$. By Lemma~\ref{lem:endpoint-sat}, $F^+$ still has no spanning path from $s$ to $B$.

Every low vertex $v \in R \setminus A$ misses $B$ in $G$: if $v$ had a neighbor $b \in B$, choosing $t \in S \setminus \{s\}$ adjacent to $b$ would give a low terminal $t$ (by the claim above) nonadjacent to $v$ with common neighbor $b$, contradicting \eqref{eq:fan-deg}. Furthermore, along $P$ from $s$ to $y$, no vertex $w \in A$ can immediately precede a vertex $b \in B$: since $w \ne y$ and $A$ is a clique in $F^+$, rotating $y$ at $w$ in $F^+$ would expose $b \in B$, impossible. Hence $P$ has no edge from $R$ to $B$, so all vertices of $B$ appear consecutively right after $s$:
\[
P = s,\ b_1, \dots, b_j,\ x, \dots, y, \qquad \text{where } \{b_1, \dots, b_j\} = B \text{ and } \{x, \dots, y\} = R.
\]
Here $x \in A$ because $b_j x \in E(G)$ and low vertices of $R$ miss $B$. Pick $t \in S \setminus \{s\}$ adjacent to $b_1$. Since $P$ is a path in the original graph $F_s$, replacing $s$ by $t$ produces a spanning path of $F_t$ starting at $t$, so $t$ is also a possible start. Applying the claim above to $t$ shows that $s$ is also low. Since $s$ and $t$ are low and share $b_1$, \eqref{eq:fan-deg} gives $st \in E(G)$. Consequently, no low vertex $v \in R \setminus A$ can be adjacent to $s$ (otherwise $v$ and $t$ would be nonadjacent low vertices sharing $s$, contradicting \eqref{eq:fan-deg}). Thus every low vertex of $R$ misses $B \cup S$ in $G$, so every component $D$ of $G[R \setminus A]$ is a low clique component of $G$ with $N_G(D) \subseteq A$.

If $|R| = 1$, then $R = \{x\}$ with $x = y$. Any neighbor of $x$ in $\{s, b_1, \dots, b_{j-1}\}$ would allow rotating $x$ on $P$ to expose a vertex of $B$, impossible, and $x$ misses $S \setminus \{s\}$. Hence $N_G(x) \subseteq \{b_j\}$, contradicting $d_G(x) \ge 3$.

Assume finally that $|R| \ge 2$. Then $|A| \ge 2$: either $R = A$, or $R \setminus A$ has a low clique component $D$, whose neighborhood $N_G(D) \subseteq A$ separates $D$ from $S$ and thus has size at least $3$. We claim that for every $z \in A \setminus \{x\}$, the induced subgraph $F^+[R]$ has a spanning $(x, z)$-path. For each component $D$ of $G[R \setminus A]$, we have $|N_G(D)| \ge 3$ and these neighborhoods are pairwise disjoint subsets of $A$. Choose $u \in N_G(D) \setminus \{x, z\}$ and a neighbor $d \in D$ of $u$. If $D = \{d\}$, pick any $v \in N_G(D) \setminus \{u\}$ and set $P_D = u, d, v$. If $|D| \ge 2$, since $G - \{u, d\}$ is connected and $S \subseteq V(G) \setminus R$ is nonempty, some $d' \in D \setminus \{d\}$ has a neighbor $v \in N_G(D) \setminus \{u\} \subseteq A \setminus \{u\}$, and traversing the clique $D$ from $d$ to $d'$ yields a path $P_D = u, d, \dots, d', v$. These paths $P_D$ are pairwise vertex-disjoint with ends in $A$, and none contains both $x$ and $z$ (since $u \notin \{x, z\}$). Adjoining every remaining vertex of $A$ as a $1$-vertex path partitions $R$ into vertex-disjoint paths whose ends lie in $A$, with $x$ and $z$ on distinct paths. Placing the path containing $x$ first (starting at $x$), the path containing $z$ last (ending at $z$), and joining all paths via edges of the clique $A$ in $F^+[R]$ yields a spanning $(x, z)$-path of $F^+[R]$.

For every $z \in A \setminus \{x\}$, replacing the $(x, y)$-suffix of $P$ by this spanning $(x, z)$-path gives a spanning $(s, z)$-path of $F^+$ beginning with $s, b_1, \dots, b_j$. As before, $z$ cannot see any vertex in $\{s, b_1, \dots, b_{j-1}\}$ (rotating $z$ there in $F^+$ would expose a vertex of $B$), and $z$ misses $S \setminus \{s\}$. Combined with the fact that all vertices of $R \setminus A$ miss $B \cup S$, every vertex of $R \setminus \{x\}$ has all its $G$-neighbors inside $R \cup \{b_j\}$, so $N_G(R \setminus \{x\}) \subseteq \{x, b_j\}$. Deleting $\{x, b_j\}$ therefore separates $R \setminus \{x\}$ from $S$ in $G$, contradicting $\kappa(G) \ge 3$.
\end{proof}

We now handle the branching case $h \ge 3$.

\begin{proposition}
\label{prop:branching-core}
If $h \ge 3$, then $H$ has an $h$-leaf spanning tree whose entire leaf set matches into $S$ in $G$.
\end{proposition}

\begin{proof}
Let $r$ be the maximum number of leaves of an $h$-leaf spanning tree of $H$ that can be matched into $S$ in $G$, and suppose for contradiction that $r < h$. Call a pair $(T, M_0)$ \emph{optimal} if $T$ is an $h$-leaf spanning tree of $H$ and $M_0$ is a matching of $r$ vertices of $L(T)$ into $S$ in $G$.

\medskip
\noindent\textbf{Claim 1.} \emph{For every $h$-leaf spanning tree $T$ of $H$, its leaf set $L(T)$ is an independent set in $H$.}

\smallskip
\noindent\emph{Proof of Claim 1.} Suppose $u, v \in L(T)$ are adjacent in $H$. Since $h \ge 3$, $T$ is not a path, so the unique $(u,v)$-path in $T$ has an internal vertex $w$ with $d_T(w) \ge 3$. Let $wz$ be an edge of that $(u,v)$-path incident with $w$, and set $T' = T + uv - wz$. Then $d_{T'}(w) = d_T(w) - 1 \ge 2$. If $z \in \{u, v\}$, then $z$ remains a leaf while the other vertex of $\{u, v\}$ acquires degree $2$. Otherwise, both $u$ and $v$ acquire degree $2$ while at most $z$ becomes a leaf. In either case $|L(T')| \le h - 1$, contradicting the minimality of $h$. \hfill$\lozenge$

\medskip
Set $\ell = \max\{0, r - 1\}$. Because $r \le h - 1$ and $h \ge 3$, we have $\ell \le h - 2$ and $\ell + 2 > r$. Call a triple $(T, P, L)$ \emph{admissible} if $T$ is an $h$-leaf spanning tree of $H$, $P$ is the path in $T$ between two distinct leaves of $T$, and $L \subseteq L(T) \setminus V(P)$ has size $\ell$ and admits a matching into $S$ in $G$. In any optimal pair $(T, M_0)$, taking $P$ to be the tree path between an $M_0$-unmatched leaf and any other leaf of $T$ leaves at least $\ell$ matched leaves outside $P$, so admissible triples exist.

\medskip
\noindent\textbf{Claim 2.} \emph{Let $R \subseteq V(H)$ contain every simple path of $H$ between any two vertices of $R$. If an admissible triple $(T, P, L)$ exists with $V(P) \subseteq R$, then there exist a nonempty low clique $U \subseteq R$ and a cut-vertex $c \in R \setminus U$ of $H$ such that:
\begin{enumerate}[\upshape(i)]
\item $N_H(U) = \{c\}$,
\item every $u \in U$ is a leaf of some $h$-leaf spanning tree of $H$ and is the end of a spanning $(c, u)$-path of $H[U \cup \{c\}]$, and
\item every terminal $s \in S$ has a neighbor in $U$ in $G$.
\end{enumerate}}

\smallskip
\noindent\emph{Proof of Claim 2.} Choose an admissible triple $(T, P, L)$ with $V(P) \subseteq R$ maximizing $|V(P)|$, and set $K = H[V(P)]$. Since $h \ge 3$, no two leaves of $T$ are adjacent in $T$, so $|V(K)| \ge 3$ and $V(K) \subsetneq V(H)$. Each component of $T - V(K)$ attaches to $P$ by a single tree edge, so replacing $P$ by any spanning path $P'$ of $K$ produces a spanning tree $T'$ of $H$ with the same $h - 2$ leaves outside $V(K)$. Since only the two ends of $P'$ can be leaves in $V(K)$, the minimality of $h$ forces both ends of $P'$ to be leaves of $T'$, giving $|L(T')| = h$. By Claim~1, these ends are nonadjacent in $H$. In particular, $K$ has no Hamilton cycle, as deleting an edge of one would yield a spanning path with adjacent ends.

Let $E$ be the set of all ends of spanning paths of $K$. We claim that $N_H(E) \subseteq V(K)$. Suppose an end $v$ of some spanning path $P'$ of $K$ has a neighbor $w \in V(H) \setminus V(K)$ in $H$ (see Figure~\ref{fig:branching-core}(a)). Let $ab$ ($a \in V(K)$, $b \notin V(K)$) be the unique edge of the replacement tree $T'$ attaching the component of $T' - V(K)$ containing $w$, and let $Q$ be the unique $(w, b)$-path in that component (with $Q = w$ if $w = b$). Since the ends of $P'$ are leaves of $T'$, $a$ is internal on $P'$, so $a \ne v$. Hence $v, w, \dots, b, a$ is a simple path in $H$ joining $v, a \in R$, forcing $V(Q) \subseteq R$. Replacing $ab$ by $vw$ in $T'$ and extending $P'$ from $v$ along $vw$ and $Q$ to $b$ produces a spanning tree $T''$ and a longer path $P''$ with $V(P'') = V(K) \cup V(Q) \subseteq R$. Because both $a$ and $b$ lie on $P''$, every leaf of $T''$ outside $P''$ belongs to the $h - 2$ leaves of $T'$ outside $V(K)$, while at most the two ends of $P''$ are leaves on $P''$. Minimality of $h$ forces equality in both bounds, so $(T'', P'', L)$ is an admissible triple in $R$ with $|V(P'')| > |V(P)|$, a contradiction. Thus $N_H(E) \subseteq V(K)$.

For every spanning $(x,y)$-path of $K$, the replacement tree $T'$ has $L \cup \{x, y\} \subseteq L(T')$. Since $|L \cup \{x, y\}| = \ell + 2 > r$, $L \cup \{x, y\}$ admits no matching into $S$ in $G$. As $L$ is independent in $H$ by Claim~1, Lemma~\ref{lem:hall-path-ends} excludes two high ends. Fixing a high end of a spanning path of $K$ if one exists, or either end of $P$ otherwise, every free end obtained by rotations in $K$ is low in $G$. Lemma~\ref{lem:low-ends} therefore gives a nonempty low clique $U \subseteq E \subseteq R$ and $c \in V(K) \setminus U \subseteq R \setminus U$ with $N_K(U) = \{c\}$ such that every $u \in U$ ends a spanning $(c, u)$-path of $K[U \cup \{c\}] = H[U \cup \{c\}]$. Since $N_H(E) \subseteq V(K)$, we have $N_H(U) = \{c\}$, proving (i). As $V(K) \subsetneq V(H)$, $H - c$ has at least two components, so $c$ is a cut-vertex of $H$. Every $u \in U \subseteq E$ becomes a leaf upon replacing $P$ by a spanning path of $K$ ending at $u$, completing (ii). Finally, for any $s \in S$, the graph $F_s - c$ is connected and $N_H(U) = \{c\}$, so $s$ must have a neighbor in $U$, proving (iii). \hfill$\lozenge$

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
    scale=0.92,
    transform shape,
    >=latex,
    vtx/.style={circle, fill=black, inner sep=1.7pt},
    open/.style={circle, draw=black, fill=white, thick, inner sep=1.7pt},
    lbl/.style={font=\footnotesize},
    comp/.style={rounded corners=8pt, draw=black!55, fill=black!4, thick}
]

%% ==================== Panel (a): Path extension inside R ====================
\begin{scope}[shift={(0,0)}]
  \draw[rounded corners=7pt, draw=black!50, dashed, fill=black!3] (-0.45,-0.55) rectangle (4.75,0.55);
  \node[lbl, anchor=north west, text=black!75] at (-0.42,-0.58) {$V(K) = V(P')$};

  \node[vtx, label={[lbl]below:$u$}] (u) at (0.0, 0.0) {};
  \node[vtx] (p2) at (1.0, 0.0) {};
  \node[vtx, label={[lbl]below:$a$}] (a0) at (2.1, 0.0) {};
  \node[vtx] (p4) at (3.2, 0.0) {};
  \node[vtx, label={[lbl]below:$v$}] (v) at (4.25, 0.0) {};

  \draw[very thick, black] (u) -- (p2) -- (a0) -- (p4) -- (v);
  \node[lbl] at (1.55, 0.27) {$P'$};

  \draw[comp] (1.10, 1.38) rectangle (4.70, 3.25);
  \node[lbl, anchor=south, text=black!75] at (2.90, 3.30) {component of $T' - V(K)$};

  \node[vtx, label={[lbl]left:$b$}] (b) at (2.1, 1.85) {};
  \node[vtx] (m1) at (2.95, 2.25) {};
  \node[vtx, label={[lbl]right:$w$}] (w) at (3.85, 1.95) {};
  \node[open, label={[lbl]left:$\in L$}] (l1) at (2.25, 2.88) {};
  \node[open, label={[lbl]right:$\in L$}] (l2) at (3.55, 2.88) {};

  \draw[semithick, black!75] (b) -- (l1);
  \draw[semithick, black!75] (m1) -- (l2);
  \draw[very thick, blue!70!black] (w) -- (m1) -- (b);

  \draw[dashed, red!75!black, thick] (a0) -- (b);
  \draw[red!75!black, thick] (1.96, 0.90) -- (2.24, 1.08);
  \draw[red!75!black, thick] (1.96, 1.08) -- (2.24, 0.90);
  \node[lbl, text=red!75!black, left] at (1.92, 0.99) {delete $ab$};

  \draw[very thick, blue!70!black] (v) to[bend right=20] (w);
  \node[lbl, text=blue!70!black, right] at (4.35, 0.99) {add $vw$};

  \node[font=\small] at (2.15, -1.35) {(a) Path extension inside $R$};
\end{scope}

%% ==================== Panel (b): Two disjoint low cliques seeing S ====================
\begin{scope}[shift={(6.4,0)}]
  % Terminal set S at top
  \draw[rounded corners=7pt, draw=black!70, fill=black!3, thick] (0.15, 2.95) rectangle (7.05, 3.68);
  \node[lbl, right] at (7.12, 3.31) {$S$};
  \node[vtx, label={[lbl]right:$s \in S$}] (s) at (3.50, 3.31) {};

  % Cut-vertex c at bottom left
  \node[vtx, label={[lbl]below:$c$}] (c) at (2.15, -0.35) {};

  % First low clique U
  \draw[rounded corners=8pt, draw=black!75, fill=black!12, thick] (0.15, 0.58) rectangle (2.15, 2.00);
  \node[lbl] at (0.58, 1.72) {$U$};
  \node[font=\scriptsize, text=black!75, align=center] at (0.95, 0.98) {low\\clique};
  \node[vtx, label={[lbl]below:$u$}] (u1) at (1.72, 1.68) {};
  \draw[thick, black!80] (c) -- (1.35, 0.58);

  % Region H - (U \cup {c}) containing U'
  \draw[rounded corners=9pt, draw=black!50, dashed, fill=black!3] (4.42, 0.30) rectangle (7.05, 2.24);
  \node[lbl, anchor=north east, text=black!75] at (7.00, 0.25) {$H - (U \cup \{c\})$};
  \draw[thick, black!80] (c) -- (4.42, 0.72);

  % Second low clique U'
  \draw[rounded corners=8pt, draw=black!75, fill=black!12, thick] (4.80, 0.58) rectangle (6.80, 2.00);
  \node[lbl] at (6.36, 1.72) {$U'$};
  \node[font=\scriptsize, text=black!75, align=center] at (6.00, 0.98) {low\\clique};
  \node[vtx, label={[lbl]below:$u'$}] (u2) at (5.24, 1.68) {};

  % Length-2 path u - s - u'
  \draw[very thick, blue!70!black] (u1) -- (s) -- (u2);

  % Anticomplete and distance-2 annotations
  \draw[dashed, red!75!black, thick] (2.15, 1.26) -- (4.80, 1.26);
  \node[font=\scriptsize, text=red!75!black, fill=white, inner sep=1.5pt] at (3.30, 1.26) {$[U, U'] = \emptyset$};
  \node[font=\scriptsize, text=blue!70!black, fill=white, inner sep=1.5pt] at (3.38, 2.04) {$d_G(u, u') = 2$};

  \node[font=\small] at (3.60, -1.35) {(b) Two low cliques meeting $S$};
\end{scope}

\end{tikzpicture}
\caption{Key structural steps in the proof of Proposition~\ref{prop:branching-core}. (a) Extending a maximal path $P'$ inside $R$ via an edge $vw$ ($w \notin V(K)$) by deleting $ab$ preserves the off-path leaf set $L$. (b) Applying Claim~2 first to $V(H)$ and then to $V(H) \setminus U$ yields two anticomplete low cliques $U, U'$ that both see every terminal $s \in S$, giving $d_G(u, u') = 2$.}
\label{fig:branching-core}
\end{figure}

\medskip
Apply Claim~2 with $R = V(H)$ to obtain a low clique $U$ and cut-vertex $c$ of $H$. Every $h$-leaf spanning tree $T$ of $H$ has exactly one leaf in $U$: at most one by Claim~1, and at least one because $T[U \cup \{c\}]$ is a tree of order at least $2$ in which every vertex of $U$ retains its full $T$-degree. Thus $T[U \cup \{c\}]$ has only two leaves ($c$ and one vertex in $U$), so it is a spanning path of $H[U \cup \{c\}]$ starting at $c$.

We claim that some optimal pair has an unmatched leaf outside $U$. Take any optimal pair $(T, M_0)$. If some leaf of $T$ outside $U$ is unmatched, we are done. Otherwise, all $h - 1 \ge 2$ leaves of $T$ outside $U$ are matched by $M_0$ (and the unique leaf in $U$ is unmatched). Pick a terminal $s \in S$ matched by $M_0$ to a leaf $v \in L(T) \setminus U$. By Claim~2(ii)–(iii), $s$ has a neighbor $u \in U$ and $H[U \cup \{c\}]$ has a spanning $(c, u)$-path $P_u$. Replacing $T[U \cup \{c\}]$ by $P_u$ in $T$ preserves the spanning tree, the degree of $c$, and all leaves outside $U$ (while replacing the leaf in $U$ by $u$), and replacing $vs$ by $us$ in $M_0$ produces an optimal pair in which $v \notin U$ is unmatched.

Now set $R' = V(H) \setminus U$. Because $N_H(U) = \{c\}$, every simple path of $H$ between two vertices of $R'$ stays in $R'$ (entering and leaving $U$ would repeat $c$). In the chosen optimal pair, there are $h - 1 \ge 2$ leaves in $R'$ and at least one of them is unmatched, so the tree path between an unmatched leaf in $R'$ and a second leaf in $R'$ yields an admissible triple inside $R'$. Applying Claim~2 to $R'$ gives a nonempty low clique $U' \subseteq R'$ such that every vertex of $U'$ is a leaf of some $h$-leaf spanning tree of $H$ and every $s \in S$ has a neighbor in $U'$. Since $c$ is a cut-vertex of $H$, $c$ cannot be a leaf of any spanning tree of $H$, so $c \notin U'$ and hence $U' \subseteq V(H) \setminus (U \cup \{c\})$. Thus $[U, U'] = \emptyset$ (see Figure~\ref{fig:branching-core}(b)). Picking any terminal $s \in S$ together with neighbors $u \in N_G(s) \cap U$ and $u' \in N_G(s) \cap U'$ yields two nonadjacent low vertices $u, u'$ at distance $2$ in $G$, contradicting \eqref{eq:fan-deg}. Therefore $r = h$.
\end{proof}

We now deduce all main theorems and corollaries.

\begin{proof}[Proof of Theorem~\ref{thm:main-kleaf}]
Fix any $k$-subset $S \subseteq V(G)$, and set $H = G - S$. Since $\kappa(G) \ge k + 1$, $H$ is connected with $|V(H)| \ge 2$ and $d_H(s) \ge 2$ for every $s \in S$. Let $h \ge 2$ be the minimum number of leaves over all spanning trees of $H$. By Proposition~\ref{prop:traceable-core} (if $h = 2$) or Proposition~\ref{prop:branching-core} (if $h \ge 3$), $H$ admits an $h$-leaf spanning tree whose entire leaf set matches into $S$ in $G$. Lemma~\ref{lem:core-matching} implies that $G$ realizes $S$, so $G$ is $k$-leaf-connected.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:dirac-kleaf}]
If $G$ is complete, Lemma~\ref{lem:bhn-basic}(iii) applies in all three parts, so assume that $G$ is not complete. For (i), every pair $x, y \in V(G)$ with $d_G(x, y) = 2$ is nonadjacent and therefore satisfies $d_G(x) + d_G(y) \ge 2\bhn(G) + 1$, giving $\max\{d_G(x), d_G(y)\} \ge \bhn(G) + 1$, so Theorem~\ref{thm:main-kleaf} applies. Part~(ii) follows immediately from (i) since $\sigma_2(G) \ge 2\delta(G) \ge 2\bhn(G) + 2$. For (iii), Lemma~\ref{lem:conn-bhn} gives $\kappa(G) \ge \delta(G) + 2 - \bhn(G) \ge k + 1$, and $\delta(G) \ge \bhn(G) + k - 1 \ge \bhn(G) + 1$ since $k \ge 2$, reducing to (ii).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main-kended}]
Form the join $J = G \vee K_k$ and set $S = V(K_k)$, so $J - S = G$ and $|V(J)| = |V(G)| + k \ge k + 2$. Deleting at most $k$ vertices from $J$ either leaves a universal vertex of $S$ or removes precisely $S$ and leaves the connected graph $G$, so $J$ is $(k+1)$-connected. By Lemma~\ref{lem:bhn-basic}(ii), $\bhn(J) = \bhn(G)$. Moreover, every pair of vertices $x, y \in V(J)$ with $d_J(x, y) = 2$ is a nonadjacent pair in $G$ and therefore satisfies
\[
\max\{d_J(x), d_J(y)\} = \max\{d_G(x), d_G(y)\} + k \ge (\bhn(G) - k + 1) + k = \bhn(J) + 1.
\]
Let $h \ge 2$ be the minimum number of leaves over all spanning trees of $G = J - S$. Applying Proposition~\ref{prop:traceable-core} (if $h = 2$) or Proposition~\ref{prop:branching-core} (if $h \ge 3$) to $J$ and $S$ yields an $h$-leaf spanning tree of $G$ whose $h$ leaves match into $S$, which forces $h \le |S| = k$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:dirac-kended}]
If $\delta(G) \ge \bhn(G) - k + 1$, then $\sigma_2(G) \ge 2\bhn(G) - 2k + 1$. Whenever $\sigma_2(G) \ge 2\bhn(G) - 2k + 1$, every pair of distinct nonadjacent vertices $u, v \in V(G)$ satisfies $\max\{d_G(u), d_G(v)\} \ge \bhn(G) - k + 1$, so Theorem~\ref{thm:main-kended} applies.
\end{proof}

%% ============================================================================
\section*{Declaration of competing interest}

The authors declare that they have no known competing financial interests or personal relationships that could have appeared to influence the work reported in this paper.

%% \section*{Acknowledgements}
%% Add grant and colleague acknowledgements here upon submission.

%% ============================================================================

\end{document}